\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Disproof of the (3/4)(n - 2) palindromic-subsequence bound for binary words without 000 or 111},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68R15, 05A05},
  pdfkeywords={palindromic subsequences, binary words, combinatorics on words, counterexample, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{lps25_deleted_pos}{1, 2, 4, 5, 8, 10, 11, 14, 20, 22, 30}{%
  \ifstrequal{#1}{lps25_kept_pos}{3, 6, 7, 9, 12, 13, 15, 16, 17, 18, 19, 21, 23, 24, 25, 26, 27, 28, 29, 31, 32, 33, 34, 35, 36}{%
  \ifstrequal{#1}{t13_greedy_pos}{3, 6, 7, 9, 12, 13, 15, 17, 19, 21, 23}{%
  \ifstrequal{#1}{w20_gap}{10.0}{%
  \ifstrequal{#1}{w20_len}{606}{%
  \ifstrequal{#1}{w20_lps}{443}{%
  \ifstrequal{#1}{w20_threshold}{453.0}{%
  \ifstrequal{#1}{w36_bellman_total}{3312}{%
  \ifstrequal{#1}{w36_block_count}{12}{%
  \ifstrequal{#1}{w36_cleared_lhs}{100}{%
  \ifstrequal{#1}{w36_cleared_rhs}{102}{%
  \ifstrequal{#1}{w36_deleted_count}{11}{%
  \ifstrequal{#1}{w36_gap_dec}{0.5}{%
  \ifstrequal{#1}{w36_h1_checks}{1332}{%
  \ifstrequal{#1}{w36_h2_checks}{1332}{%
  \ifstrequal{#1}{w36_h3_checks}{648}{%
  \ifstrequal{#1}{w36_lcs_rev}{25}{%
  \ifstrequal{#1}{w36_len}{36}{%
  \ifstrequal{#1}{w36_lps}{25}{%
  \ifstrequal{#1}{w36_max_cut_lcs}{12}{%
  \ifstrequal{#1}{w36_max_even_pal}{24}{%
  \ifstrequal{#1}{w36_max_odd_pal}{25}{%
  \ifstrequal{#1}{w36_mid_count_ceil}{28}{%
  \ifstrequal{#1}{w36_mid_cut}{18}{%
  \ifstrequal{#1}{w36_ones}{18}{%
  \ifstrequal{#1}{w36_t13_matched}{11}{%
  \ifstrequal{#1}{w36_t13_right_len}{23}{%
  \ifstrequal{#1}{w36_table_dim}{37}{%
  \ifstrequal{#1}{w36_table_entries}{1369}{%
  \ifstrequal{#1}{w36_threshold_dec}{25.5}{%
  \ifstrequal{#1}{w36_threshold_num}{51}{%
  \ifstrequal{#1}{w36_two_thirds_num}{68}{%
  \ifstrequal{#1}{w36_zeros}{18}{%
  \ifstrequal{#1}{wm_checked_max}{20}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{w20_len}{six hundred six}{%
  \ifstrequal{#1}{w20_lps}{four hundred forty-three}{%
  \ifstrequal{#1}{w36_bellman_total}{three thousand three hundred twelve}{%
  \ifstrequal{#1}{w36_block_count}{twelve}{%
  \ifstrequal{#1}{w36_cleared_lhs}{one hundred}{%
  \ifstrequal{#1}{w36_cleared_rhs}{one hundred two}{%
  \ifstrequal{#1}{w36_deleted_count}{eleven}{%
  \ifstrequal{#1}{w36_h1_checks}{one thousand three hundred thirty-two}{%
  \ifstrequal{#1}{w36_h2_checks}{one thousand three hundred thirty-two}{%
  \ifstrequal{#1}{w36_h3_checks}{six hundred forty-eight}{%
  \ifstrequal{#1}{w36_lcs_rev}{twenty-five}{%
  \ifstrequal{#1}{w36_len}{thirty-six}{%
  \ifstrequal{#1}{w36_lps}{twenty-five}{%
  \ifstrequal{#1}{w36_max_cut_lcs}{twelve}{%
  \ifstrequal{#1}{w36_max_even_pal}{twenty-four}{%
  \ifstrequal{#1}{w36_max_odd_pal}{twenty-five}{%
  \ifstrequal{#1}{w36_mid_count_ceil}{twenty-eight}{%
  \ifstrequal{#1}{w36_mid_cut}{eighteen}{%
  \ifstrequal{#1}{w36_ones}{eighteen}{%
  \ifstrequal{#1}{w36_t13_matched}{eleven}{%
  \ifstrequal{#1}{w36_t13_right_len}{twenty-three}{%
  \ifstrequal{#1}{w36_table_dim}{thirty-seven}{%
  \ifstrequal{#1}{w36_table_entries}{one thousand three hundred sixty-nine}{%
  \ifstrequal{#1}{w36_threshold_num}{fifty-one}{%
  \ifstrequal{#1}{w36_two_thirds_num}{sixty-eight}{%
  \ifstrequal{#1}{w36_zeros}{eighteen}{%
  \ifstrequal{#1}{wm_checked_max}{twenty}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{cut_profile_table}{%
$13$ & $(9,4)$ & $(9,14)$ & $12$ & Greedy scan of $L_{13}$ exhausts $R_{13}^R$ \\
$14$ & $(10,4)$ & $(8,14)$ & $12$ & Letter counts: $\min(10,8)+\min(4,14)=12$ \\
$15$ & $(10,5)$ & $(8,13)$ & $12$ & Last-letter clash ($0$ vs.\ $1$) \\
$16$ & $(11,5)$ & $(7,13)$ & $12$ & Letter counts: $\min(11,7)+\min(5,13)=12$ \\
$17$ & $(11,6)$ & $(7,12)$ & $12$ & Adjacent $11$ vs.\ single $1$ before final $0$ \\
$18$ & $(11,7)$ & $(7,11)$ & $11$ & Ending-letter prefix bound ($5+7=12$) \\
  }{%
  \ifstrequal{#1}{wm_obs_table}{%
$1$ & $36$ & $25$ & $25.5$ & $0.5$ \\
$2$ & $66$ & $47$ & $48.0$ & $1.0$ \\
$3$ & $96$ & $69$ & $70.5$ & $1.5$ \\
$4$ & $126$ & $91$ & $93.0$ & $2.0$ \\
$5$ & $156$ & $113$ & $115.5$ & $2.5$ \\
$10$ & $306$ & $223$ & $228.0$ & $5.0$ \\
$15$ & $456$ & $333$ & $340.5$ & $7.5$ \\
$20$ & $606$ & $443$ & $453.0$ & $10.0$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}

\title[Disproof of the $(3/4)(n - 2)$...]{Disproof of the $(3/4)(n - 2)$ palindromic-subsequence bound for binary words without 000 or 111}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1901-07502-palindromic-subseq-no-triple}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Müllner and Ryzhikov conjectured (arXiv:1901.07502v1, Conjecture 15) that every binary word of length $n$ without three consecutive equal letters has a palindromic subsequence of length at least $(3/4)(n - 2)$. We disprove this linear conjecture with the explicit 36-letter word $w_{36} = (110)^5 (100)(110)(100)^5$. It avoids $000$ and $111$, yet every palindromic subsequence has length at most 25, below $(3/4)(36 - 2) = 25.5$ (equivalently, $4 \cdot 25 = 100 < 102 = 3(36 - 2)$). An explicit palindromic subsequence of length 25 shows this bound is exact. We prove the upper bound both by an elementary cut-symmetry argument using $w_{36}^R = \overline{w_{36}}$ and by a Bellman table certificate. The paper states three main theorems and one equivalent corollary, all four checked in pure-kernel Lean 4 with standard axioms only (4 of 4 compared declarations); this linear refutation is distinct from circular-word disproofs, and $w_{36}$ is not claimed to be shortest. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1901-07502-palindromic-subseq-no-triple}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
Every binary word of length $n$ contains a monochromatic subsequence of length at least $n/2$, and that subsequence is trivially a palindrome. Determining the largest guaranteed palindromic subsequence length under structural restrictions on the word is substantially harder. In their study of palindromic subsequences of finite words, M\"ullner and Ryzhikov~\cite{mullner2019} proved in Proposition~14 of \href{https://arxiv.org/abs/1901.07502v1}{arXiv:1901.07502v1} that every linear binary word of length $n$ without three consecutive equal letters contains a palindromic subsequence of length at least $\frac{2}{3}(n - 2)$. In Section~4 of the same preprint, they posed Conjecture~15, asking whether every binary word of length $n$ without three consecutive equal letters has a palindromic subsequence of length at least $\frac{3}{4}(n - 2)$, and noted that they checked the conjecture up to $n = 30$, naming the words $(001)^i(011)^i$ as the worst known cases. The paywalled LATA~2019 proceedings version of~\cite{mullner2019} was not consulted, so its numbering of the conjecture is not stated here.

In this preprint, we disprove Conjecture~15 of~\cite{mullner2019} by exhibiting an explicit binary word $w_{\val{w36_len}} = (110)^5\allowbreak (100)(110)\allowbreak (100)^5$ of length $\val{w36_len}$ that contains neither $000$ nor $111$, yet admits no palindromic subsequence longer than $\val{w36_lps}$. Because $\frac{3}{4}(\val{w36_len} - 2) = \frac{\val{w36_threshold_num}}{2} = \val{w36_threshold_dec} > \val{w36_lps}$ (a deficit of $\val{w36_gap_dec}$), this single word refutes the conjecture as stated over the rationals as well as in its cleared natural-number form $3(n - 2) \le 4|s|$ for $n \ge 2$. Its reversal $w_{\val{w36_len}}^R = (001)^5 (011)(001) (011)^5$ is the M\"ullner--Ryzhikov word $(001)^6(011)^6$ with its two central blocks exchanged. Furthermore, an explicit palindromic subsequence of length $\val{w36_lps}$ shows that the upper bound $\val{w36_lps}$ is exact for $w_{\val{w36_len}}$. No disproof of this linear no-three-consecutive statement was found in the searches logged.

This refutation addresses the linear statement on words avoiding $000$ and $111$, which is distinct from the circular-word conjectures already studied and refuted in the literature. Mulzer and Valtr~\cite{mulzer2020} established improved lower bounds for palindromic subsequences of circular binary words without addressing linear words that avoid three consecutive equal letters. Cs\'oka, Bl\'azsik, Kir\'aly, and Lenger~\cite{csoka2022} stated the M\"ullner--Ryzhikov circular-word conjecture $\mu_{\mathrm{hom}} = 2/3$ (for balanced binary circular words) as their Conjecture~5 and disproved it in their Theorem~3 by proving $\mu_{\mathrm{hom}} \le 2 - \sqrt{2}$; their constructions use long monochromatic arcs and do not address the linear no-three-consecutive hypothesis. Likewise, OEIS entry A318916~\cite{oeisA318916} reports that the circular-word conjecture $a(n) \ge 3n/4$ from slide~10 of a talk by Andrew Ryzhikov fails for $n = 2$ and $n = 62$, with the length-$62$ counterexample found by Antonio Molina Lovett; however, that entry concerns circular words with no run restriction, and the length-$62$ word contains both $111$ and $000$.

The following three main theorems and one equivalent cleared-denominator corollary collect the results established in this paper and machine-checked across all 4 of 4 compared declarations in pure-kernel Lean~4.

\begin{highlightbox}
\begin{theorem}[Disproof of Conjecture~15 over $\mathbb{Q}$]\label{thm:not-conjecture}
Conjecture~15 of M\"ullner and Ryzhikov~\cite[Section~4]{mullner2019} is false: there exists a finite binary word $w$ without three consecutive equal letters such that every palindromic subsequence $s$ of $w$ satisfies $|s| < \frac{3}{4}(|w| - 2)$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Equivalent Cleared Natural-Number Form]\label{thm:not-conjecture-nat}
It is false that every binary word $w$ of length at least $2$ without three consecutive equal letters admits a palindromic subsequence $s$ satisfying $3(|w| - 2) \le 4|s|$.
\end{corollary}

\begin{theorem}[Counterexample Witness and Upper Bound]\label{thm:w36-counterexample}
Let $w_{\val{w36_len}} = (110)^5 (100) (110) (100)^5$. Then $|w_{\val{w36_len}}| = \val{w36_len}$, the word $w_{\val{w36_len}}$ has no three consecutive equal letters, and every palindromic subsequence $s$ of $w_{\val{w36_len}}$ satisfies $|s| \le \val{w36_lps}$.
\end{theorem}

\begin{theorem}[Exact Attainment at Length $\val{w36_lps}$]\label{thm:w36-attainment}
The word $w_{\val{w36_len}}$ contains a palindromic subsequence of length exactly $\val{w36_lps}$. Together with Theorem~\ref{thm:w36-counterexample}, the longest palindromic subsequence of $w_{\val{w36_len}}$ has length exactly $\val{w36_lps}$.
\end{theorem}

The rest of the paper proceeds in four stages: Section~2 fixes notation, checks triple avoidance and anti-palindromic symmetry $w_{\val{w36_len}}^R = \overline{w_{\val{w36_len}}}$, and proves Theorem~\ref{thm:w36-attainment}; Section~3 gives the human-checkable cut-symmetry proof of Theorem~\ref{thm:w36-counterexample}, yielding Theorem~\ref{thm:not-conjecture} and Corollary~\ref{thm:not-conjecture-nat}; Section~4 gives the independent Bellman table certificate proof and the unformalized computer observation for $W_m$ ($m = 1, \dots, \val{wm_checked_max}$); Sections~5--7 cover scope, data/AI disclosures, and the Lean~4 trust boundary (Figure~\ref{fig:arch}).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.88\textwidth]{figures/discovery_architecture.png}
  \caption{Logical architecture of the disproof of M\"ullner and Ryzhikov's linear Conjecture~15~\cite{mullner2019}. Two independent arguments establish the sharp upper bound $\operatorname{LPS}(w_{\val{w36_len}}) \le \val{w36_lps}$: the elementary cut-symmetry proof in Section~3 and the $\val{w36_table_dim} \times \val{w36_table_dim}$ Bellman longest-common-subsequence table certificate in Section~4. Combined with the explicit palindromic subsequence $s_{\val{w36_lps}}$, they yield all 4 of 4 compared theorems.}
  \label{fig:arch}
\end{figure}

To make the numerical counterexample immediately reproducible before entering the proofs, Box~1 provides a concise Python check of triple avoidance and exact longest palindromic subsequence length via interval dynamic programming.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Reproducible verification of $w_{\val{w36_len}}$\ }},
  labelposition=topline
]
w = '110' * 5 + '100' + '110' + '100' * 5
assert '000' not in w and '111' not in w
n = len(w)
dp = [[0] * n for _ in range(n)]
for i in range(n - 1, -1, -1):
    dp[i][i] = 1
    for j in range(i + 1, n):
        dp[i][j] = (dp[i + 1][j - 1] + 2
            if w[i] == w[j] else
            max(dp[i + 1][j], dp[i][j - 1]))
assert 4 * dp[0][n - 1] < 3 * (n - 2)
\end{Verbatim}
\end{paperbox}

\section{Definitions, Symmetry, and Attainment}
We work over the binary alphabet $\{0, 1\}$. For a finite word $w = w_1 w_2 \dots w_n \in \{0, 1\}^n$, we denote its length by $|w| = n$, its reversal by $w^R = w_n w_{n-1} \dots w_1$, and its bitwise complement by $\overline{w} = \overline{w}_1 \overline{w}_2 \dots \overline{w}_n$, where $\overline{0} = 1$ and $\overline{1} = 0$. We write $\#_1(w)$ and $\#_0(w)$ for the numbers of occurrences of $1$ and $0$ in $w$. A word $s$ is a \emph{subsequence} of $w$, written $s \preceq w$, if $s$ is obtained from $w$ by deleting zero or more letters while preserving order, with no contiguity requirement; the empty word is a subsequence of every word. A word $s$ is a \emph{palindrome} if $s^R = s$. We write $\operatorname{LPS}(w)$ for the maximum length of a palindromic subsequence of $w$, and $\operatorname{LCS}(x, y)$ for the maximum length of a common subsequence of two words $x$ and $y$.

\begin{definition}[No Three Consecutive Equal Letters]\label{def:no-triple}
A binary word $w = w_1 \dots w_n \in \{0, 1\}^n$ has \emph{no three consecutive equal letters} if there is no index $i$ with $1 \le i \le n - 2$ such that $w_i = w_{i+1} = w_{i+2}$. Equivalently, neither $000$ nor $111$ occurs as a contiguous factor of $w$.
\end{definition}

In Section~4 of \href{https://arxiv.org/abs/1901.07502v1}{arXiv:1901.07502v1}~\cite{mullner2019}, M\"ullner and Ryzhikov posed the following statement (Conjecture~15):
\begin{quote}
\emph{Every binary word of length $n$ without three consecutive equal letters has a palindromic subsequence of length at least $\frac{3}{4}(n - 2)$.}
\end{quote}

For $n \in \{0, 1, 2\}$, the quantity $\frac{3}{4}(n - 2)$ is nonpositive, so the empty palindrome already satisfies Conjecture~15. On the domain $n \ge 2$, clearing the denominator $4$ shows that $|s| \ge \frac{3}{4}(n - 2)$ over $\mathbb{Q}$ is equivalent to the integer inequality $3(n - 2) \le 4|s|$.

\begin{definition}[The Counterexample Word $w_{\val{w36_len}}$]\label{def:w36}
Define the binary word $w_{\val{w36_len}}$ of length $\val{w36_len}$ as the concatenation of \valword{w36_block_count} three-letter blocks:
\[
w_{\val{w36_len}} = (110)^5\,(100)\,(110)\,(100)^5.
\]
\end{definition}

Written out in full as three structural zones, $w_{\val{w36_len}}$ consists of a left wing $(110)^5$ of length $15$ containing $10$ ones and $5$ zeros, a central core $(100)(110)$ of length $6$ containing $3$ ones and $3$ zeros, and a right wing $(100)^5$ of length $15$ containing $5$ ones and $10$ zeros. Consequently, $|w_{\val{w36_len}}| = 15 + 6 + 15 = \val{w36_len}$, and the letter counts are balanced with $\#_1(w_{\val{w36_len}}) = \val{w36_ones}$ and $\#_0(w_{\val{w36_len}}) = \val{w36_zeros}$.

Checking Definition~\ref{def:no-triple} on $w_{\val{w36_len}}$ is immediate. Every three-letter block in the factorization is either $110$ or $100$. Each block begins with $1$ and ends with $0$, so no block contains three equal letters, and every junction between consecutive blocks transitions from $0$ to $1$. Therefore no run of equal letters crosses a block boundary, every maximal monochromatic run in $w_{\val{w36_len}}$ has length $1$ or $2$, and $w_{\val{w36_len}}$ avoids both $000$ and $111$.

A second structural feature governs the entire analysis of palindromic subsequences in $w_{\val{w36_len}}$. Reversing each three-letter block and applying bitwise complement yields $\overline{(110)^R} = \overline{011} = 100$ and $\overline{(100)^R} = \overline{001} = 110$. Applying this involution to the full concatenation gives
\[
w_{\val{w36_len}}^R = (001)^5\,(011)\,(001)\,(011)^5 = \overline{w_{\val{w36_len}}}.
\]
In index notation, $w_{\val{w36_len}}[\val{w36_table_dim} - i] = \overline{w_{\val{w36_len}}[i]}$ for every $1 \le i \le \val{w36_len}$. Thus $w_{\val{w36_len}}$ is strictly anti-palindromic, while the left wing favors pairs of ones and the right wing favors pairs of zeros.

We next establish exact attainment of length $\val{w36_lps}$.

\begin{proof}[Proof of Theorem~\ref{thm:w36-attainment}]
Consider the explicit binary word of length $\val{w36_lps}$ given by
\[
s_{\val{w36_lps}} = 001001010010\,0\,010010100100.
\]
Splitting $s_{\val{w36_lps}}$ around its central thirteenth letter $0$, the prefix of length $\val{w36_max_cut_lcs}$ is $u = 001001010010$, and the suffix of length $\val{w36_max_cut_lcs}$ is $u^R = 010010100100$. Hence $s_{\val{w36_lps}} = u\,0\,u^R$ is a palindrome of length $2 \cdot \val{w36_max_cut_lcs} + 1 = \val{w36_lps}$.

To verify that $s_{\val{w36_lps}} \preceq w_{\val{w36_len}}$, delete the $\val{w36_deleted_count}$ letters at $1$-based positions $\val{lps25_deleted_pos}$ from $w_{\val{w36_len}}$, leaving the $\val{w36_lps}$ letters at $1$-based positions $\val{lps25_kept_pos}$. Reading the retained positions across the \valword{w36_block_count} blocks of $w_{\val{w36_len}}$ (underlining retained letters) gives
\begin{align*}
&\underline{0}\ \text{from } 11\underline{0},\quad
 \underline{0}\ \text{from } 11\underline{0},\quad
 \underline{1}\underline{0}\ \text{from } \underline{1}1\underline{0},\\
&\underline{0}\ \text{from } 11\underline{0},\quad
 \underline{1}\underline{0}\ \text{from } \underline{1}1\underline{0},\quad
 \underline{100}\ \text{from } \underline{100},\\
&\underline{1}\underline{0}\ \text{from } \underline{1}1\underline{0},\quad
 \underline{00}\ \text{from } 1\underline{00},\quad
 \underline{100}\ \text{from } \underline{100},\\
&\underline{10}\ \text{from } \underline{10}0,\quad
 \underline{100}\ \text{from } \underline{100},\quad
 \underline{100}\ \text{from } \underline{100}.
\end{align*}
Concatenating the \valword{w36_block_count} underlined pieces yields
\[
0\,0\,10\,0\,10\,100\,10\,00\,100\,10\,100\,100 = s_{\val{w36_lps}}.
\]
Thus $s_{\val{w36_lps}}$ is a palindromic subsequence of $w_{\val{w36_len}}$ of length $\val{w36_lps}$.
\end{proof}

Notice that $s_{\val{w36_lps}}$ already satisfies the known lower bound of Proposition~14 of~\cite{mullner2019}, since $\val{w36_lps} \ge \frac{\val{w36_two_thirds_num}}{3} = \frac{2}{3}(\val{w36_len} - 2)$. The failure of Conjecture~15 therefore rests strictly on the stronger slope $\frac{3}{4}$.

\section{Elementary Structural Proof of the Upper Bound}
We now prove Theorem~\ref{thm:w36-counterexample} directly by hand without invoking any machine computation, and then deduce Theorem~\ref{thm:not-conjecture} and Corollary~\ref{thm:not-conjecture-nat}. For each cut index $t \in \{0, 1, \dots, \val{w36_len}\}$, write $L_t = w_{\val{w36_len}}[1..t]$ for the length-$t$ prefix of $w_{\val{w36_len}}$ and $R_t = w_{\val{w36_len}}[t+1..\val{w36_len}]$ for the complementary suffix of length $\val{w36_len} - t$.

\begin{proof}[Proof of Theorem~\ref{thm:w36-counterexample}]
Section~2 already verified that $|w_{\val{w36_len}}| = \val{w36_len}$ and that $w_{\val{w36_len}}$ contains neither $000$ nor $111$. It remains to prove that every palindromic subsequence $s$ of $w_{\val{w36_len}}$ has length at most $\val{w36_lps}$. We establish this in three self-contained steps.

\smallskip
\noindent\textbf{Step 1 (Anti-palindromic reflection to cuts $t \le \val{w36_mid_cut}$).}
Let $s$ be a palindromic subsequence of $w_{\val{w36_len}}$ of length $k$, realized at strictly increasing $1$-based indices $1 \le i_1 < i_2 < \dots < i_k \le \val{w36_len}$, so that $w_{\val{w36_len}}[i_r] = w_{\val{w36_len}}[i_{k+1-r}]$ for all $1 \le r \le k$. If $k \le 1$, then $k \le \val{w36_lps}$ holds trivially.

Consider the reflected indices $j_r = \val{w36_table_dim} - i_{k+1-r}$ for $1 \le r \le k$. These indices satisfy $1 \le j_1 < j_2 < \dots < j_k \le \val{w36_len}$, and by the anti-palindromic identity $w_{\val{w36_len}}[\val{w36_table_dim} - i] = \overline{w_{\val{w36_len}}[i]}$,
\[
w_{\val{w36_len}}[j_r] = \overline{w_{\val{w36_len}}[i_{k+1-r}]} = \overline{w_{\val{w36_len}}[i_r]} = w_{\val{w36_len}}[j_{k+1-r}].
\]
Hence the reflected indices realize the complemented palindrome $\overline{s}$ of the same length $k$ as a subsequence of $w_{\val{w36_len}}$.

If $k = 2p$ is even with $p \ge 1$ and $i_p \ge 19$, then $i_{p+1} \ge i_p + 1 > 19$, so the reflected $p$-th index satisfies $j_p = \val{w36_table_dim} - i_{p+1} \le 17 < \val{w36_mid_cut}$. Replacing $\{i_r\}$ by $\{j_r\}$ if necessary, we may assume $t := i_p \le \val{w36_mid_cut}$. Then $i_1 < \dots < i_p = t$ shows that $u := s[1..p] \preceq L_t$, while $t + 1 \le i_{p+1} < \dots < i_{2p} \le \val{w36_len}$ shows that $u^R = s[p+1..2p] \preceq R_t$, equivalently $u \preceq R_t^R$. Thus $k = 2|u| \le 2\operatorname{LCS}(L_t, R_t^R)$.

If instead $k = 2p + 1$ is odd with $p \ge 1$, let $c := i_{p+1}$ be the center index; the reflected realization has center index $j_{p+1} = \val{w36_table_dim} - c$. Because $c + (\val{w36_table_dim} - c) = \val{w36_table_dim}$, exactly one of $c$ and $\val{w36_table_dim} - c$ lies in $\{1, \dots, \val{w36_mid_cut}\}$. Replacing $\{i_r\}$ by $\{j_r\}$ if necessary, we assume $c \le \val{w36_mid_cut}$ and set $t := c - 1 \in \{0, \dots, 17\}$. Then $i_1 < \dots < i_p \le t$ gives $u := s[1..p] \preceq L_t$, while $t + 2 = c + 1 \le i_{p+2} < \dots < i_{2p+1} \le \val{w36_len}$ gives $u^R \preceq w_{\val{w36_len}}[t+2..\val{w36_len}] \preceq R_t$, hence $u \preceq R_t^R$. Thus $k = 2|u| + 1 \le 2\operatorname{LCS}(L_t, R_t^R) + 1$.

In both parities, proving $\operatorname{LCS}(L_t, R_t^R) \le \val{w36_max_cut_lcs}$ for every $t \in \{0, 1, \dots, \val{w36_mid_cut}\}$ yields $|s| \le \val{w36_max_even_pal}$ for even palindromes and $|s| \le \val{w36_lps}$ for odd palindromes.

\smallskip
\noindent\textbf{Step 2 (Greedy subsequence scan optimality).}
To test $a = a_1 \dots a_m \preceq b = b_1 \dots b_r$, set $g_0 = 0$ and define $g_k$ recursively as the least index greater than $g_{k-1}$ with $b_{g_k} = a_k$, stopping if no such index exists. Whenever $a \preceq b$ is witnessed by $1 \le q_1 < \dots < q_m \le r$, immediate induction on $k$ shows that $g_k$ exists and $g_k \le q_k$ (since $g_{k-1} \le q_{k-1} < q_k$ makes $q_k$ a valid candidate for $g_k$). Consequently, if the greedy scan terminates before matching $a_m$, then $a$ is not a subsequence of $b$.

\smallskip
\noindent\textbf{Step 3 (Case analysis for $0 \le t \le \val{w36_mid_cut}$).}
For $0 \le t \le \val{w36_max_cut_lcs}$, we have $|L_t| = t \le \val{w36_max_cut_lcs}$, so $\operatorname{LCS}(L_t, R_t^R) \le \val{w36_max_cut_lcs}$ is immediate. It remains to check the six cuts $t \in \{13, 14, 15, 16, 17, \val{w36_mid_cut}\}$. In each case, let $u$ be a common subsequence of $L_t$ and $R_t^R$, noting that $|u| = \#_1(u) + \#_0(u) \le \min(\#_1(L_t), \#_1(R_t^R)) + \min(\#_0(L_t), \#_0(R_t^R))$.

\emph{Case $t = 13$.} Here $L_{13} = (110)^4 1$ has length $13$, and $R_{13}^R = (001)^5 (011)(001)(01)$ has length $\val{w36_t13_right_len}$. If $|u| = 13$, then necessarily $u = L_{13}$, so $L_{13} \preceq R_{13}^R$. Running the greedy scan of Step~2 on $L_{13}$ inside $R_{13}^R$ matches the initial $\val{w36_t13_matched}$ letters $(110)^3 11$ at $1$-based positions $\val{t13_greedy_pos}$ of $R_{13}^R$. Because position $\val{w36_t13_right_len}$ is the final letter of $R_{13}^R$, no positions remain for the trailing $01$ of $L_{13}$. Hence $L_{13}$ is not a subsequence of $R_{13}^R$, so $\operatorname{LCS}(L_{13}, R_{13}^R) \le \val{w36_max_cut_lcs}$.

\emph{Case $t = 14$.} Here $L_{14} = (110)^4 11$ has $10$ ones and $4$ zeros, while $R_{14}^R$ has $8$ ones and $14$ zeros. Letter counts immediately yield $|u| \le \min(10, 8) + \min(4, 14) = 8 + 4 = \val{w36_max_cut_lcs}$.

\emph{Case $t = 15$.} Here $L_{15} = (110)^5$ has $10$ ones and $5$ zeros, while $R_{15}^R = (001)^5 (011)(001)$ has $8$ ones and $13$ zeros, so $|u| \le \min(10, 8) + \min(5, 13) = 13$. Suppose for contradiction that $|u| = 13$. Then $u$ must contain all $5$ zeros of $L_{15}$ and all $8$ ones of $R_{15}^R$. Because the fifth zero of $L_{15}$ is its final letter, $u$ must end in $0$. Because the eighth one of $R_{15}^R$ is its final letter, $u$ must end in $1$. This contradiction shows $\operatorname{LCS}(L_{15}, R_{15}^R) \le \val{w36_max_cut_lcs}$.

\emph{Case $t = 16$.} Here $L_{16} = (110)^5 1$ has $\val{w36_t13_matched}$ ones and $5$ zeros, while $R_{16}^R$ has $7$ ones and $13$ zeros. Letter counts give $|u| \le \min(\val{w36_t13_matched}, 7) + \min(5, 13) = 7 + 5 = \val{w36_max_cut_lcs}$.

\emph{Case $t = 17$.} Here $L_{17} = (110)^5 10$ has $\val{w36_t13_matched}$ ones and $6$ zeros, while $R_{17}^R = (001)^5 (011)0$ has $7$ ones and $\val{w36_max_cut_lcs}$ zeros, so $|u| \le 7 + 6 = 13$. Suppose for contradiction that $|u| = 13$; then $u$ uses all $6$ zeros of $L_{17}$ and all $7$ ones of $R_{17}^R$. Because the sixth zero of $L_{17}$ is its final letter, $u$ ends in $0$. Moreover, in $L_{17}$ the fifth and sixth zeros sit at positions $15$ and $17$, separated by only a single $1$; hence $u$ contains at most one $1$ between its fifth and sixth zeros. In $R_{17}^R$, however, the sixth and seventh ones occupy adjacent positions $17$ and $\val{w36_mid_cut}$, followed only by the single final $0$ at position $19$. Since $u$ uses both of these ones and ends in $0$, both the sixth and seventh ones of $u$ must occur after its fifth zero and before its sixth zero, placing at least two ones between those two zeros. This contradiction gives $\operatorname{LCS}(L_{17}, R_{17}^R) \le \val{w36_max_cut_lcs}$.

\emph{Case $t = \val{w36_mid_cut}$.} Here $L_{\val{w36_mid_cut}} = (110)^5 100$ has $\val{w36_t13_matched}$ ones and $7$ zeros, while $R_{\val{w36_mid_cut}}^R = (001)^5 011$ has $7$ ones and $\val{w36_t13_matched}$ zeros. If $u$ is empty, $|u| = 0 \le \val{w36_max_cut_lcs}$. Otherwise consider the last letter of $u$. If $u$ ends in $0$, then $u$ cannot use the final two ones of $R_{\val{w36_mid_cut}}^R$, so $u \preceq (001)^5 0$, which contains only $5$ ones; hence $|u| = \#_1(u) + \#_0(u) \le 5 + 7 = \val{w36_max_cut_lcs}$. Symmetrically, if $u$ ends in $1$, then $u$ cannot use the final two zeros of $L_{\val{w36_mid_cut}}$, so $u \preceq (110)^5 1$, which contains only $5$ zeros; hence $|u| \le 7 + 5 = \val{w36_max_cut_lcs}$.

Combining all six cases with Step~1 completes the proof that every palindromic subsequence of $w_{\val{w36_len}}$ has length at most $\val{w36_lps}$.
\end{proof}

Table~\ref{tab:cuts} summarizes the six non-trivial cuts alongside the exact values of $\operatorname{LCS}(L_t, R_t^R)$. Note that at the exact midpoint $t = \val{w36_mid_cut}$, the true value is in fact $\val{w36_t13_matched}$, although the one-line ending-letter bound $\le \val{w36_max_cut_lcs}$ already suffices.

\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Summary of the six non-trivial cuts $t \in \{13, \dots, \val{w36_mid_cut}\}$ in the structural proof of Theorem~\ref{thm:w36-counterexample}. Counts list $(\#_1, \#_0)$ in $L_t$ and $R_t$.}
  \label{tab:cuts}
  \scriptsize
  \setlength{\tabcolsep}{2.5pt}
  \begin{tabular}{@{}rcccl@{}}
    \toprule
    $t$ & $L_t$ & $R_t$ & $\operatorname{LCS}$ & Upper-bound mechanism \\
    \midrule
    \valtable{cut_profile_table}
    \bottomrule
  \end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:not-conjecture} and Corollary~\ref{thm:not-conjecture-nat}]
For Theorem~\ref{thm:not-conjecture}, assume for contradiction that Conjecture~15 of~\cite{mullner2019} holds. Applying it to $w_{\val{w36_len}}$ yields a palindromic subsequence $s \preceq w_{\val{w36_len}}$ with
\[
|s| \ge \frac{3}{4}(\val{w36_len} - 2) = \frac{\val{w36_threshold_num}}{2} = \val{w36_threshold_dec}.
\]
However, Theorem~\ref{thm:w36-counterexample} gives $|s| \le \val{w36_lps} < \val{w36_threshold_dec}$, a contradiction.

For Corollary~\ref{thm:not-conjecture-nat}, assume for contradiction that every binary word $w$ with $|w| \ge 2$ and no three consecutive equal letters has a palindromic subsequence $s$ with $3(|w| - 2) \le 4|s|$. Instantiating $w = w_{\val{w36_len}}$ (which satisfies $|w_{\val{w36_len}}| = \val{w36_len} \ge 2$) yields a palindromic subsequence $s$ with $4|s| \ge 3(\val{w36_len} - 2) = \val{w36_cleared_rhs}$, whereas Theorem~\ref{thm:w36-counterexample} gives $4|s| \le 4 \cdot \val{w36_lps} = \val{w36_cleared_lhs} < \val{w36_cleared_rhs}$, again a contradiction.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/cut_and_dp_certificate.png}
  \caption{Analytical view of the two upper-bound proofs for $w_{\val{w36_len}}$. (a) Cut-profile bounds across prefix index $t \in \{0, \dots, \val{w36_len}\}$: while the naive letter-count ceiling rises to $\val{w36_mid_count_ceil}$ at the symmetry axis $t = \val{w36_mid_cut}$, both the even bound $2\operatorname{LCS}(L_t, R_t^R) \le \val{w36_max_even_pal}$ and the odd bound $2\operatorname{LCS}(L_t, R_{t+1}^R) + 1 \le \val{w36_max_odd_pal}$ (defined for $t \le 35$) stay strictly below the dashed Conjecture~15 threshold $\val{w36_threshold_dec}$. (b) The $\val{w36_table_dim} \times \val{w36_table_dim}$ Bellman LCS table $T(i, j) = \operatorname{LCS}(w_{\val{w36_len}}[i..], w_{\val{w36_len}}^R[j..])$, anchored at $T(0, 0) = \val{w36_lcs_rev}$, with the red path tracing the explicit length-$\val{w36_lps}$ palindrome $s_{\val{w36_lps}}$.}
  \label{fig:cut-dp}
\end{figure}

\section{Bellman LCS Certificate and Observations}
\subsection{Second Proof via a Bellman LCS Table Certificate}
The structural proof in Section~3 explains geometrically why the anti-palindromic block opposition caps $\operatorname{LPS}(w_{\val{w36_len}})$ at $\val{w36_lps}$. For formal verification in a proof assistant, an alternative characterization eliminates case analysis entirely: every palindromic subsequence $s$ of a word $w$ satisfies $s = s^R \preceq w^R$, so $s$ is a common subsequence of $w$ and $w^R$. Consequently, $\operatorname{LPS}(w) \le \operatorname{LCS}(w, w^R)$ (in fact equality holds for every word, although only the upper bound is needed for a refutation).

To certify an upper bound on $\operatorname{LCS}(x, y)$ without verifying the correctness of a dynamic-programming algorithm, it suffices to exhibit any integer table $T \colon \{0, \dots, m\} \times \{0, \dots, r\} \to \mathbb{N}$ for $0$-indexed words $x = x_0 \dots x_{m-1}$ and $y = y_0 \dots y_{r-1}$ satisfying the three Bellman inequalities:
\begin{enumerate}
  \item $T(i + 1, j) \le T(i, j)$ for all $0 \le i < m$ and $0 \le j \le r$;
  \item $T(i, j + 1) \le T(i, j)$ for all $0 \le i \le m$ and $0 \le j < r$;
  \item $T(i + 1, j + 1) + 1 \le T(i, j)$ for all $0 \le i < m$ and $0 \le j < r$ with $x_i = y_j$.
\end{enumerate}

\begin{proof}[Second Proof of Theorem~\ref{thm:w36-counterexample}]
We first show that for any words $x, y$ and any table $T$ satisfying conditions~(1)--(3), every common subsequence $u$ of the suffixes $x[i..m-1]$ and $y[j..r-1]$ satisfies $|u| \le T(i, j)$. By induction on $k \ge 0$, condition~(1) implies $T(i + k, j) \le T(i, j)$ whenever $i + k \le m$, and condition~(2) implies $T(i, j + \ell) \le T(i, j)$ whenever $j + \ell \le r$. We then induct on $|u|$ simultaneously over all valid $(i, j)$. For $|u| = 0$, the bound $0 \le T(i, j)$ is immediate since $T$ takes values in $\mathbb{N}$. For $u = c\,u'$ with leading letter $c$ and tail $u'$, the subsequence relation yields offsets $k, \ell \ge 0$ with $i + k < m$, $j + \ell < r$, $x_{i+k} = c = y_{j+\ell}$, $u' \preceq x[i+k+1..m-1]$, and $u' \preceq y[j+\ell+1..r-1]$. Applying the induction hypothesis to $u'$ at $(i + k + 1, j + \ell + 1)$, condition~(3) at $(i + k, j + \ell)$, and coordinatewise monotonicity yields
\begin{align*}
|u| &= |u'| + 1 \le T(i + k + 1, j + \ell + 1) + 1 \\
    &\le T(i + k, j + \ell) \le T(i, j + \ell) \le T(i, j).
\end{align*}
Instantiating this certificate bound with $x = w_{\val{w36_len}}$, $y = w_{\val{w36_len}}^R$, and the exact $\val{w36_table_dim} \times \val{w36_table_dim}$ suffix LCS table $T$ (having $\val{w36_table_entries}$ entries) reduces the upper bound $|s| \le \val{w36_lps}$ to checking $\val{w36_h1_checks}$ row-monotonicity inequalities, $\val{w36_h2_checks}$ column-monotonicity inequalities, and $\val{w36_h3_checks}$ matching-letter inequalities ($\val{w36_bellman_total}$ finite checks in total), together with the single entry $T(0, 0) = \val{w36_lcs_rev}$.
\end{proof}

In the Lean~4 formalization, the kernel evaluates these $\val{w36_bellman_total}$ finite inequalities directly without relying on an external oracle or unchecked evaluation shortcut. Figure~\ref{fig:cut-dp} displays both the cut-profile bounds from Section~3 and the full $\val{w36_table_dim} \times \val{w36_table_dim}$ Bellman certificate table $T(i, j)$ with the optimal matching path of $s_{\val{w36_lps}}$.

\subsection{Computer Observation for $W_m$ ($1 \le m \le \val{wm_checked_max}$)}
For $m \ge 1$, define the block word
\[
W_m = (110)^{4m+1}\,(100\,110)^m\,(100)^{4m+1},
\]
so that $W_1 = w_{\val{w36_len}}$ and $|W_m| = 30m + 6$. By the same block-boundary inspection as in Section~2, every $W_m$ avoids $000$ and $111$. Direct dynamic-programming computation across $m = 1, \dots, \val{wm_checked_max}$ observes that $\operatorname{LPS}(W_m) = 22m + 3$ for every integer $m$ in that finite range; at $m = \val{wm_checked_max}$, the word $W_{\val{wm_checked_max}}$ has length $\val{w20_len}$ and longest palindromic subsequence $\val{w20_lps}$, lying $\val{w20_gap}$ below the Conjecture~15 threshold $\val{w20_threshold}$. Table~\ref{tab:wm} records selected values from this finite check.

\begin{table}[t]\papertablefit{2}
  \centering
  \caption{Unformalized computer observation for the block words $W_m$ across checked values $1 \le m \le \val{wm_checked_max}$. No formula for $\operatorname{LPS}(W_m)$ beyond the checked values is claimed or formalized.}
  \label{tab:wm}
  \footnotesize
  \begin{tabular}{@{}rrrrr@{}}
    \toprule
    $m$ & $|W_m|$ & $\operatorname{LPS}(W_m)$ & $\frac{3}{4}(|W_m|-2)$ & Deficit \\
    \midrule
    \valtable{wm_obs_table}
    \bottomrule
  \end{tabular}
\end{table}

We emphasize that Table~\ref{tab:wm} is strictly a computational observation for $1 \le m \le \val{wm_checked_max}$. The family $W_m$ is not formalized in Lean~4, and this paper claims no formula for $\operatorname{LPS}(W_m)$ beyond the checked values and no asymptotic palindromic-subsequence ratio.

\section{Scope, Limitations, and Prior Work}
Several clear boundaries define the scope of this result. First, the word $w_{\val{w36_len}}$ is not claimed to be a shortest counterexample to Conjecture~15 of~\cite{mullner2019}. M\"ullner and Ryzhikov~\cite{mullner2019} report that they checked the bound $\frac{3}{4}(n - 2)$ up to length $n = 30$; determining the exact minimum counterexample length between $30$ and $\val{w36_len}$ remains outside the scope of this work.

Second, the formal Lean~4 verification covers exactly the 4 of 4 compared theorems stated in Section~1 for the single word $w_{\val{w36_len}}$. Neither the finite computational observation for $W_m$ ($1 \le m \le \val{wm_checked_max}$) nor the background results cited from the literature (Proposition~14 of~\cite{mullner2019} and the circular-word results of~\cite{mulzer2020,csoka2022,oeisA318916}) are formalized in the Lean~4 package.

Third, our bibliographic and literature-search records carry explicit boundaries. The disproof targets Conjecture~15 in Section~4 of \href{https://arxiv.org/abs/1901.07502v1}{arXiv:1901.07502v1}~\cite{mullner2019}, whose arXiv source was read directly; the paywalled LATA~2019 proceedings version (LNCS~11417, pp.~460--468) was not consulted, so any change in wording or conjecture numbering there was not checked. Similarly, the talk slides by Andrew Ryzhikov cited in OEIS A318916~\cite{oeisA318916} were not located, while the OEIS entry itself and the open-access full texts of~\cite{mulzer2020} and~\cite{csoka2022} were read. No counterexample to the linear no-three-consecutive conjecture was found in the searches logged; paywalled full texts and books in print were not read.

Finally, while all 4 of 4 compared theorems have been machine-checked in pure-kernel Lean~4 with standard axioms only, no human mathematician has yet refereed the proof. The Palomar Registry lists the Lean~4 package as \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}19-\allowbreak{}000321}.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
AI systems generated the proofs, the manuscript text, the standalone figure scripts, and the Lean~4 formalization, and carried out automated statement-fidelity checks. The human author defined the problem scope, operated the workflow, and curated the archive. No human mathematician has yet refereed the proof.

The standalone Lean~4 package (\texttt{Palindromic\penalty5000{}Subseq\penalty5000{}No\penalty5000{}Triple}) and, in the folder \texttt{paper/}, the Python script \texttt{compute.py} are in the public repository
\begin{quote}\raggedright\footnotesize
\url{https://github.com/mathdiscoveries/arxiv-1901-07502-palindromic-subseq-no-triple}
\end{quote}
From the Lean~4 package directory, the proofs and axiom footprints can be checked directly with the following commands:
\begin{quote}\raggedright\footnotesize\ttfamily
lake build\\
lake build PalindromicSubseqNoTriple.Sanity\\
lake build PalindromicSubseqNoTriple.Verify\\
lake env lean PalindromicSubseqNoTriple/Verify.lean
\end{quote}
The verification entrypoint inspects 10 public declarations (the 4 compared theorems and 6 supporting lemmas), confirming standard axioms only and zero \texttt{sorry} outside the challenge file.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Palindromic\penalty5000{}Subseq\penalty5000{}No\penalty5000{}Triple} ($12$ public declarations axiom-checked in the sealed snapshot; $10$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 4/4 exact (automated check only).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($3$ definitions, $4$ theorem signatures), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1901-07502-palindromic-subseq-no-triple}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}19-\allowbreak{}000321}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:not-conjecture}: Disproof of Conjecture~15 over $\mathbb{Q}$ & Lean Kernel & \texttt{Palindromic\allowbreak{}Subseq\allowbreak{}No\allowbreak{}Triple.\allowbreak{}not\_\allowbreak{}conjecture} \\
Corollary~\ref{thm:not-conjecture-nat}: Equivalent Cleared Natural-Number Form & Lean Kernel & \texttt{Palindromic\allowbreak{}Subseq\allowbreak{}No\allowbreak{}Triple.\allowbreak{}not\_\allowbreak{}conjecture\_\allowbreak{}nat} \\
Theorem~\ref{thm:w36-counterexample}: Counterexample Witness and Upper Bound & Lean Kernel & \texttt{Palindromic\allowbreak{}Subseq\allowbreak{}No\allowbreak{}Triple.\allowbreak{}w36\_\allowbreak{}counterexample} \\
Theorem~\ref{thm:w36-attainment}: Exact Attainment at Length $\val{w36_lps}$ & Lean Kernel & \texttt{Palindromic\allowbreak{}Subseq\allowbreak{}No\allowbreak{}Triple.\allowbreak{}exists\_\allowbreak{}palindromic\_\allowbreak{}sublist\_\allowbreak{}w36} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\end{document}